\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[final,hidelinks]{hyperref}
\usepackage[expansion=false]{microtype}
\hypersetup{
 pdftitle={Learning monotone decision trees from partial certificate lists},
 pdfauthor={Nazeeh Abdul-Hadi},
 pdfsubject={Proper learning under the uniform distribution},
 pdfkeywords={Monotone Boolean functions, threshold degree, membership queries, decision trees}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\eps}{\varepsilon}
\newcommand{\bits}{\{0,1\}}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ee}{\mathbb E}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\fbs}{\operatorname{fbs}}
\newcommand{\thd}{\deg_{\pm}}
\newcommand{\CalP}{\mathcal P}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\title[Partial certificate lists]{Learning monotone decision trees\\from partial certificate lists}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}
\begin{abstract}
We learn an increasing Boolean function by deterministic
membership queries. The function has an ordinary decision tree
with at most $s$ leaves. The output is an explicit ordinary tree of uniform
error at most $\eps$. Suppose every restriction has an input of
fractional block sensitivity at most $k$. Our first algorithm
takes $s^{O(k+1)}\poly(n,1/\eps)$ time. By a theorem of Kothari,
Kovacs-Deak, Wang and Yang this gives polynomial time at every fixed
threshold degree, with no representation or margin supplied.
We also obtain polynomial time for hidden formulas of fixed height
on disjoint inputs whose gates obey the same condition for fixed $k$.
We use incomplete lists of certificates, find common modules of two
monotone functions bounding the target, and cover the lists by
families with nested cores. Finally, on a family of increasing
targets, splitting by high frequency in the complete lists or by
high influence can require superpolynomially many leaves even at
fixed error below one half.
\end{abstract}
\maketitle

\section{Introduction}

A membership query to a Boolean function gives one label. For an
increasing function it can give much more. If the label is one,
turn off as many of the ones as possible without changing the
label. The surviving ones force the answer on a subcube. A
symmetric procedure applies to zeros. An exact tree with $s$ leaves
limits the total number of distinct minimal certificates obtained
in this way to $s$.

There are two difficulties with using this observation to learn
an ordinary decision tree. A short list may be missing decisive
certificates, and even two complete lists leave the problem of
choosing individual tests. In our algorithms a missing certificate
can invalidate a proposed tree. We use the failure to enlarge a
global list and pay for the entire failed construction. For the
second difficulty we first give a condition under which a frequent
coordinate always exists. To handle hidden compositions we need
a further step. We group certificates in a way that keeps the cost
of testing a single input of an outer gate under control, even if
that input stands for a large tree.

\subsection{Model and results}
The question is the monotone-target milestone of Blanc, Lange,
Qiao and Tan~\cite[Section~4]{problem}. Given $n\ge0$, $s\ge1$
and $0<\eps<1$, the learner may make adaptive membership queries to
an unknown increasing $f\colon\bits^n\to\bits$. There exists an
exact tree with at most $s$ leaves, called a comparison tree.
The learner must write an ordinary decision tree $T$ with
\[
               \Pr_{X\ {\rm uniform}}[T(X)\ne f(X)]\le\eps .
\]
Every internal node tests one coordinate. Identical subtrees
count separately wherever they occur. Polynomial growth in the
number of leaves is allowed, and the output function may fail to
be increasing. The goal is polynomial total time in $n,s,1/\eps$
with success probability at least $2/3$. All upper bounds here
are deterministic. We allow the cost of reading the parameters
and arithmetic on their binary encodings, with rational $\eps$.
Logarithms are binary unless specified otherwise.

At $x$, a sensitive block for $g$ is a set of coordinates whose
simultaneous flip changes the answer. Write $\fbs(g,x)$ for the
largest sum of nonnegative weights on these blocks subject to a
total weight of at most one through each coordinate. Put
\[
         \kappa(f)=\max_\rho\min_x \fbs(f_\rho,x),
\]
where $\rho$ ranges over all restrictions and $x$ over the
corresponding free cube. This is the downward closure of best-case
fractional block sensitivity, denoted $\fbs^\downarrow_{\min}$ in
\cite{kkwy}. A constant has value zero. Write $\thd(f)$ for the least
degree of a real polynomial strictly positive on the ones and
strictly negative on the zeros.

\begin{theorem}\label{th:simple}
There is a learner in the above model with total running time
\[
        s^{O(1+\kappa(f))}\poly(n,1/\eps).
\]
In particular the time is $s^{O(1+\thd(f)^2)}\poly(n,1/\eps)$.
Neither parameter nor a polynomial representing $f$ is needed.
\end{theorem}

The second assertion uses \cite[Theorem~7]{kkwy}. The coefficients
may have either sign. For example, monotonicity of the integer
score $n\sum_i x_i-\sum_{ij\in E}x_ix_j$ follows from the change
in the score upon raising a bit, for any simple graph with $n$
vertices. Thresholding this score, at any level, gives instances
of the theorem.

\begin{definition}
A formula of height at most $h$ has single input bits as leaves,
increasing gates at its internal nodes, and at most $h$ internal
nodes on any path. Input sets of siblings are disjoint. An input
may be unused. A constant is allowed at height zero. We simplify
away constants, projections and irrelevant slots.
\end{definition}

\begin{theorem}\label{th:composed}
Suppose $f$ has such a formula with $\kappa(g)\le k$ at each gate,
where $k\ge1$ is an integer. No bound on the arities is needed.
Put
\[
 D=\min\big\{n,\,3\big((64k)^{2h}\cl{\log(2s)}+
                          \cl{\log(1/\eps)}\big)\big\}.
\]
A learner given only the original inputs and oracle takes
$\poly(n,s,2^D)$ total time and writes at most $2^D$ leaves.
In particular, fixed height and fixed threshold degree at every
gate suffice for polynomial time.
\end{theorem}

This conclusion does not follow by applying
Theorem~\ref{th:simple} to the whole formula. For example, let
$f$ be the OR of $w$ disjoint ANDs, each of width $w$. Both kinds
of gate have $\kappa=1$. At the all-zero input of $f$ one can
pack the $w$ ANDs. At the all-one input one can pack $w$ disjoint
sets each choosing one position per AND. As shown below, the two
corners suffice for computing the minimum for a monotone function.
Thus $\kappa(f)\ge w$.

Our third result, Theorem~\ref{th:greedy}, concerns unrestricted
increasing targets. A split rule can use either of the two lists
of all minimal certificates, or the uniform influences of the
current restriction. Even allowing a choice among many high ranks
in each rule and some other tests, this can force a tree of size
$\exp((\log s)^{4/3-o(1)})$ at every fixed error below $1/2$.
The list qualifier is important. Incomplete lists can give
different choices on the same function.

\subsection{Related work and scope}
Blanc, Lange, Qiao and Tan~\cite{blqt} gave an almost-polynomial
proper learner. The monotone case remains one of the questions
in~\cite{problem}. The present results do not give a polynomial
time bound for all increasing targets. In particular, lower
bounds for prescribed tests leave other constructions open.

For disjoint compositions we use the module theory of
Bioch~\cite{bioch} and the decomposition of partitive
families~\cite{chm,mm}. We build on the forced-enlargement and tree
cost arguments of~\cite{sub} and the use of prices at hidden DNF
and CNF gates in~\cite{width}. Those works also address forms of
overlap at tests of dominant variables. Here we work with
disjoint substitution and do not require the ability to recover
the gate functions exactly. A gate can have large minimal
certificates of both signs. Our main additions for this setting
are the use of simultaneous rectangular decompositions of two
incomplete lists, the cover by nested cores, and a way to pay for
a slot differently when it occurs outside the core. We compare
the last result with the influence constructions of
Wang~\cite{wang} and the mixed short-certificate rule of
\cite{greedy} in Section~\ref{sec:bad}.

\section{Splitting with two unfinished lists}\label{sec:first}

A $b$-row is a set of coordinates which, when fixed to $b$, forces
the value $b$. We call the corresponding subcube its cone. Its
extreme point has all remaining coordinates $1-b$. A prime is an
inclusion-minimal row. For an increasing function a minimal
certificate uses only bits equal to its value. Write $\CalP_b(f)$
for the primes of sign $b$. Rows of opposite signs intersect.

\begin{lemma}\label{le:basic}
One has $|\CalP_0(f)|+|\CalP_1(f)|\le s$. Given a point of sign
$b$ we can find a prime of that sign supported on its $b$ bits in
at most $n$ further queries. Every prime after a restriction lifts
to a prime before the restriction with the same free positions.
\end{lemma}
\begin{proof}
If two distinct positive extremes reach the same leaf, their
coordinatewise minimum reaches it too, contrary to minimality.
For negative extremes use the maximum. The two signs occupy
different leaves. To find a prime, try turning each favorable
bit adverse, keeping the change if the answer stays $b$.
A failed deletion stays impossible by monotonicity. For lifting,
start at the extreme on the restricted cube with the fixed bits
in place. A free position of the prime cannot disappear in the
global minimization, since restoring the prescribed favorable
pins would contradict its necessity.
\end{proof}

\begin{lemma}\label{le:heavy}
Let $g$ be nonconstant and put $q=\min_x\fbs(g,x)$. For each
sign take any finite nonempty list of rows of that sign with
nonnegative weights of positive total. Repetitions are allowed.
In at least one list some coordinate carries at least a $1/q$
fraction of the total weight.
\end{lemma}
\begin{proof}
Choose $x$ attaining the minimum. Use the list of sign
$b=1-g(x)$. For each row change just the positions in it where
$x$ differs from $b$. This gives a nonempty sensitive block
contained in the row. If the maximum incident weight of a
coordinate is $\Delta$, divide all weights by $\Delta$ and
combine equal blocks. This is a feasible packing of value
$W/\Delta$, where $W$ is the total weight of the list.
\end{proof}

For increasing $g$, at the $1-b$ corner the minimal sensitive
blocks are exactly the $b$ primes. The same argument transports
any packing of them to any input with value $1-b$. Thus $q$ is
the lesser of the two corner values.

\subsection{The algorithm}
Maintain two initially empty lists of global primes. Each pass
has a depth limit $d$, initially zero. At a node query the two
extreme completions of the path. If they agree, write the correct
leaf. If they differ and the depth is $d$, write zero and
count one unresolved node. At an earlier nonconstant node, in each
list retain the rows consistent with the assignments on the path
and delete their fixed positions. If desired, remove duplicates
and supersets within a list. A surviving subset will cover any
future projection of a discarded superset.

If a list is empty, take the extreme completion favorable to
that sign and minimize \emph{globally}. This can undo favorable
pins along the path, but it cannot introduce a favorable bit in
conflict with the path. Hence the new prime was absent from the
global list. Insert it and restart the pass. Otherwise take a
coordinate of maximum relative frequency over both lists, test it,
and predict the sign of the list that selected it. Predictions are
for accounting only. Build both subtrees, without sharing.

In a completed pass with $m$ unresolved nodes, return the tree
if $m2^{-d}\le\eps$. Otherwise increase $d$ by one and retain
the lists. The algorithm always stops by $d=n$. Every unresolved
node has exactly the indicated probability, including nodes reached
by very unlikely sequences of answers.

\begin{lemma}\label{le:mistakes}
If every path has at most $r$ incorrect predictions, the uniform
mass reaching $d$ fresh tests is at most $2^r(3/4)^d$.
\end{lemma}
\begin{proof}
Along a uniform path each next prediction is wrong with
conditional probability $1/2$. After early termination continue
with independent fair coins for the mistake indicators. Their sum
$Z$ over $d$ rounds satisfies $\ee 2^{-Z}=(3/4)^d$. Reaching $d$
implies $Z\le r$, giving the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:simple}, first assertion]
Constants are handled at the root. Put $k=\cl{\kappa(f)}\ge1$
in the analysis. Before a test the product of the two counts
is positive and at most $s^2$. It never increases during a
pass, and on a mistake it falls by a factor at most $1-1/k$
by Lemma~\ref{le:heavy}. Indeed the projected rows force their
signs on the current restriction. As $(1-1/k)^k\le1/2$, there
are at most $r=1+2k\cl{\log s}$ mistakes on a path, including
the possible last loss to zero. By Lemma~\ref{le:mistakes} it
suffices to reach
\[
               d=\min\{n,\,3(r+\cl{\log(1/\eps)})\},
\]
since $(3/4)^3<1/2$. With the cap $n$ all leaves are determined.
At most $s$ passes are abandoned by Lemma~\ref{le:basic}. There
are at most $d+1$ completed passes, and each attempt, successful
or otherwise, visits fewer than $2^{d+1}$ nodes. The work per
node is polynomial in $n,s$ and the parameter encoding lengths.
\end{proof}

\subsection{Consequences of low sign degree}
Kothari, Kovacs-Deak, Wang and Yang~\cite[Theorem~7]{kkwy}
proved
\[
             \kappa(f)\le \frac{\pi^2}{2}\,\thd(f)^2.
\]
This gives the second assertion of Theorem~\ref{th:simple}.
For clarity we derive the frequency estimate directly in our
setting. The analytic argument below adapts their proof to a list
by putting one selector on each copy of a row.

\begin{proposition}\label{pr:cheb}
Suppose a nonconstant Boolean function $g$ agrees in sign with
a nonzero multilinear polynomial $p$ of degree at most $d$, where
zero values of $p$ are allowed on either sign. For two weighted
lists as in Lemma~\ref{le:heavy}, one list has a coordinate of
relative weight at least $2/(\pi^2d^2)$.
\end{proposition}
\begin{proof}
Choose a Boolean vertex $z$ maximizing $|p|$ and rescale, reversing
the orientation if needed, so $p(z)=1$. Multilinear interpolation
gives $|p|\le1$ on the continuous cube. Every point with label
opposite to $g(z)$ has $p\le0$.

Use the opposite list. First take rational weights, clear
denominators and repeat rows according to multiplicity. Suppose
there are $M$ occurrences and the maximum coordinate count is
$\Delta$. Repeat the whole list a further $a$ times, $a\ge1$.
Put $L=a\Delta$, $u=\cl{\pi\sqrt L/2}$, and let $T_u$ be the
Chebyshev polynomial $T_u(\cos t)=\cos(ut)$. Set
\[
        Q(t)=\tfrac12\{1-T_u(1-(1-\cos(\pi/u))t)\}.
\]
Then $Q(0)=0$, $Q(1)=1$, and $0\le Q(t)\le1$ on $[0,L]$,
by $1-\cos(\pi/u)\le\pi^2/(2u^2)$.

Assign a selector bit to each occurrence. Let $t_i$ sum the
selectors of rows requiring a change of $z_i$. In $p$ substitute
$z_i+(1-2z_i)Q(t_i)$ for coordinate $i$. The resulting polynomial
has degree at most $du$ and absolute value at most one on Boolean
selectors. Its value at zero is one and on every singleton it is
nonpositive, because selecting just that row forces its sign.
Multilinearize in the selectors and restrict to the diagonal
$(t,\ldots,t)$ on $[0,1]$. The resulting polynomial $P$ is still
bounded by one in absolute value, and
\[
             P'(0)\le-aM
\]
by summing the singleton differences from the value at zero.

The endpoint derivative bound for degree $m$ on $[0,1]$ is
$2m^2$. Indeed on $[-1,1]$ interpolate at $\cos(j\pi/m)$ for
$0\le j\le m$. At $1$ the derivatives of the Lagrange basis
polynomials have alternating signs $(-1)^j$, by their product
form. Their absolute values therefore sum to $T_m'(1)=m^2$.
Rescale and reflect the interval. Hence $aM\le2d^2u^2$.
Letting $a$ tend to infinity gives $M/\Delta\le\pi^2d^2/2$.
Approximation by rational weights proves the general statement.
\end{proof}

A strict sign polynomial restricts to one for every cofactor,
after multilinearization. For a weak sign polynomial, the argument
needs a nonzero witness on each nonconstant restriction. A
witness that vanishes identically on a smaller cube gives no
information there. For monotone $g$ the same calculation also
bounds the best-case fractional packing by taking an
optimal rational packing of opposite primes at the corner. Such a
packing exists by finite linear programming and its maximum load is one by scaling.

\begin{proposition}\label{pr:positive}
If $f$ is a threshold of a nonnegative linear combination of
monomials of degrees at most $d$, then $\kappa(f)\le d+1$.
\end{proposition}
\begin{proof}
In a nonconstant restriction remove the constant term and
normalize the total remaining weight to one. Write the test as
a score at least $\theta$, where $0<\theta\le1$. Sample a
monomial according to weight and then one of its positions
uniformly. If $\theta\ge1/(d+1)$, every positive prime contains
the entire sampled monomial with probability at least $1/(d+1)$.
Otherwise each negative prime meets the sampled monomial with
probability greater than $d/(d+1)$, so it contains the sampled
position with probability at least $1/(d+1)$. On the indicated
side sum over any fractional packing of primes. The expected load
of the sampled position is at most one, giving the result via the
corner description.
\end{proof}

\section{Finding blocks from partial information}\label{sec:blocks}

We turn to Theorem~\ref{th:composed}. In this section the lists
remain fixed until we discover a new global prime, at which point
we start again. We will need to recognize a block even when the
known rows fail to describe the whole target.

\subsection{Witnesses and the two bounding functions}
Start with a prime for a nonconstant target. Whenever a known
prime $P$ contains $i$, require a known opposite prime $Q$ with
$P\cap Q=\{i\}$. If none is known, turn $i$ adverse at the
extreme of $P$ and shrink for the opposite sign. The resulting
prime must meet $P$, so it is a new $Q$ as required. Continue
until every entry has a witness. Lemma~\ref{le:basic} bounds all
additions, including those in subsequent passes.

Let $K=(K_0,K_1)$ be the two lists, with duplicates removed.
Their unions are the same set $I$ of variables. Temporarily pin
the other variables to zero, obtaining a restriction $g$.
All known rows are still primes, since they still force and the
witnesses still forbid deletions. Every prime of $g$ missing from
$K$ lifts to a new global prime, as all known rows are in $I$.
Define
\[
  l(x)=\ind\{\exists P\in K_1,\ x_i=1\ \forall i\in P\},
  \qquad
  u(x)=1-\ind\{\exists Q\in K_0,\ x_i=0\ \forall i\in Q\}.
\]
Thus $l\le g\le u$. Both $l$ and $u$ depend on every coordinate
in $I$. We call $K$ the partial problem of separating the two
unions of cones. A separator can label points in the gap
arbitrarily. More generally we use such pairs of antichains on
their common support whenever opposite rows intersect and all
entries have witnesses.

A nonempty set $S$ is a \emph{module} of a function on its
relevant inputs if fixing the exterior of $S$ always gives either
a constant or the same nonconstant function on $S$. We call
a nonconstant section active. In this case one can substitute
that function for a single position in an outer function.
For a pair of lists call $S$ \emph{rectangular} if, for either
sign, whenever $P,Q$ are rows of that sign meeting $S$, the row
\[
                   (P\cap S)\cup(Q\setminus S)
                   \tag{M}\label{eq:mix}
\]
is on the same list.

\begin{lemma}\label{le:rect}
The rectangular sets are precisely the common modules of $l,u$.
For any such set we obtain two partial problems. The inner lists
are the nonempty traces on $S$. In the outer lists replace every
nonempty trace by the same formal position $v$. Both problems
inherit intersection of opposite rows and witnesses for every
entry. Either pair of bounds can be obtained by a simultaneous
restriction of the original pair, up to renaming.
\end{lemma}
\begin{proof}
In a disjoint substitution, a prime of sign $b$ consists of a
prime of the outer gate with every position replaced independently
by a prime of sign $b$ of the corresponding block. Indeed at the
extreme point the set of blocks giving $b$ must be minimal for
the gate. Otherwise all pins in one of these blocks could be
removed. Each chosen block must itself use a minimal row.
Conversely deleting any single pin from such a union changes a
necessary block. Apply this observation to $l$ for ones and $u$
for zeros. It gives~\eqref{eq:mix} for any common module.

Conversely, rectangularity gives exactly the independent choices
in this product description. The traces of each sign form an
antichain since comparable distinct traces could be combined
with the same exterior. Contracted rows also form an antichain,
by the same reasoning for rows through $v$ and by the original
antichain property for any comparison with a row avoiding $v$.
Applying the product description in reverse to the two endpoints
gives a common module.

Opposite contracted rows meet. To check intersection inside $S$,
take a witness pair meeting at one position of $S$. Combine its
two exteriors with any two opposite nonempty traces by
rectangularity. Their exteriors are disjoint, so the traces meet.
Projecting the witnesses at any inside entry gives inner witnesses.
For a contracted row through $v$, project a witness at a position
of its trace. For any outside entry $i$, a witness at $i$ may
have a trace on $S$ too. If both traces were nonempty they would
meet inside $S$, contradicting the singleton intersection.
Thus the projected witness works also in this case.

Two opposite rows meeting just at $i$ specify consistent values
away from $i$. Fix those values, completing any unspecified
positions arbitrarily. Both bounds on that edge equal the literal
at $i$. Such an edge in the inner problem exposes the outer
pair. At an edge for $v$ in the outer problem, fix its other
positions to expose the inner pair.
\end{proof}

The observation about outside entries is needed when a proposed
block is a common module of the endpoints but is not a module
of $g$. We will use Lemma~\ref{le:rect} repeatedly on disjoint
blocks. The contracted lists then record just the sets of blocks
met by rows. Unions of whole blocks that are rectangular stay
rectangular on contraction, by~\eqref{eq:mix}. Rectangularity
also passes to a corresponding set of blocks within a rectangular
section, by taking traces. Conversely a module of the common
inner problem is rectangular in the original problem, by the
same product rule.

\subsection{A search that finds enough rectangles}
The following enlargement argument is from~\cite[Section~3]{sub}.
We include it because the test which calls it here comes from a
missing recombination.

\begin{lemma}\label{le:force}
Suppose two active $S$-sections of an increasing function differ
at an indicated input. With $O(n^2)$ membership queries one can
find a position outside $S$ in every module containing $S$.
\end{lemma}
\begin{proof}
Let $x,y$ be the two exteriors. Move $y$ toward $x$ one bit at
a time, keeping activity and disagreement at the indicated input.
If a move preserves activity but gives agreement there, return
its bit. A move outside a containing module $M$ cannot change one
active $S$-section into a different active section.

Suppose no single move preserves activity. Upward moves now give
constant one and downward moves constant zero. Making precisely
the remaining moves inside $M$ would give the active reference
section. Consequently each direction has at least one move
inside $M$, since moving in only one direction would already make
the result constant. For each upward move $i$, let $D_i$ be the
set of downward moves $j$ for which doing both gives constant one.
If $i\in M$, then $D_i$ contains only moves in $M$. In fact a
downward move outside $M$ giving constant zero on $S$ fixes the
whole $M$-section to zero, since an active $M$-section would leave
the original active $S$-section. Likewise if $i\notin M$, then
$D_i$ contains every downward move in $M$.

Choose $i$ minimizing $|D_i|$. If $i\notin M$, comparison with
an upward move inside $M$ shows $D_i$ is exactly the downward
moves in $M$. Thus any member of $D_i$ works for every $M$, and
if $D_i$ is empty return $i$. There are at most $n$ single-move
rounds with at most $n$ tests each, followed by one matrix of
pairs. Activity and constancy take just two corner queries.
\end{proof}

\begin{lemma}\label{le:enough}
In polynomial time one can obtain a new global prime or establish
that every module of $g$ is rectangular for the current lists.
\end{lemma}
\begin{proof}
For every pair of positions start $S$ at that pair. Check all
recombinations~\eqref{eq:mix}. If a row is missing, work in the
orientation where its sign is one, complementing inputs and output
if necessary. Write $A=P\cap S$, $B=Q\cap S$, $E=Q\setminus S$,
and denote by $F_E$ the section with ones outside $S$ precisely
on $E$. The missing row is $A\cup E$. If this is a prime of $g$,
lift it and restart.

Otherwise, if the row fails to force or an inside bit is
redundant, compare $F_E$ with $F_{P\setminus S}$ on $A$ or
the indicated deletion. Both are active by minimality of the
original rows. If $j\in E$ is redundant, $F_{E\setminus\{j\}}$
takes value one on $A$ but zero on $B$ by minimality of $Q$.
This section is active and differs from $F_E$ on $B$.
Use Lemma~\ref{le:force} to enlarge $S$ and repeat.
The complementary orientation has the same modules.

At termination each seed has grown to a rectangle contained in
every genuine module of $g$ containing that seed. Common modules
are closed under unions of intersecting members, by the module
property recalled below. For a module with at least two elements,
take the union over its pairs containing any one fixed member.
The result is exactly the module. Each seed grows at most $n$
times, and all checks use lists of size at most $s$.
\end{proof}

\subsection{The canonical tree}
Sets overlap if they meet and neither contains the other.
We recall the increasing case of the three modules theorem
\cite{bioch,width}. Two overlapping modules have as modules their
union and the three nonempty pieces in the Venn diagram. The active
function on the union is an AND or an OR of functions on these
pieces. In particular the symmetric difference is also a module.

Here is a short derivation. Write $X$ for the intersection and
$Y,Z$ for the two differences, with inputs $x,y,z$. For any
active exterior of the union the function there can be written
in the two forms
\[
                    P_z(m(x,y))=Q_y(n(x,z))
\]
for increasing unary maps, with $m,n$ the two module functions.
Both families contain the identity. Indeed if the first has only
constants, the expression depends only on $z$. No $Q_y$ can then
be the identity since $n$ uses $X$, so the entire section would
be constant. Choose $a,c$ so $m(x,a)$ and $n(x,c)$ each vary with
$x$. Using an identity from the other family shows $Q_a,P_c$
are identities. Thus $v(x)=m(x,a)=n(x,c)$ takes both values, and
\[
                m(x,y)=Q_y(v(x)),\qquad n(x,z)=P_z(v(x)).
\]
This fixes the two families independently of the active exterior
and shows that their maps commute. By relevance of $Y,Z$, each
has a constant member. All such members have the same value
since opposite constants do not commute. Value zero gives AND,
and value one gives OR.

The common modules therefore form a partitive family. A member is
strong if no member overlaps it. By the partitive decomposition
theorem~\cite{chm,mm}, the strong sets form a rooted tree with
universe $I$, singleton leaves and the following alternatives at
an internal node. Either all unions of its children are members
(the complete case), or no nontrivial proper union is. For two
children take the complete convention. At a complete node the
quotient on the children is AND or OR at each endpoint. Indeed
every pair is a module and its essential binary function is AND
or OR. Overlapping pairs have the same connective by the preceding
argument. Combining them gives this same connective on the node.
The two endpoints agree. A lower OR and upper AND violate the
sandwich, while a lower AND and upper OR violate the singleton
witness condition.

To compute this tree run the pair procedure again, testing a
missing mix on the endpoint for the sign under consideration.
There it cannot be a \emph{prime}, even if it forces the sign.
Enlargement is now forced inside every common module containing
the seed. This gives the least rectangular set for each pair.
A member is strong exactly when no such least set overlaps it.
Indeed, from an overlapping witness take a pair with one position
inside and one outside the member. Starting with a pair closure,
repeatedly union with any overlapping pair closure. Each step stays
inside every strong container of the pair. The result is its least
strong container. Every nonsingleton strong member arises from
a pair in distinct children. All these operations take polynomial
time.

\section{What one slot can cost}\label{sec:cost}

The next two sections give the quantitative part of the
composition theorem. A slot is a single formal input of a gate.
When it is tested in a plan, an entire program on raw input bits
may have to run. The ordinary comparison tree may interleave
the blocks in any way. We first give a lower bound on its cost.

\subsection{Partial problems and directional costs}
A partial problem $J$ prescribes labels on two disjoint sets of
points. A tree separating them can label all other points as it
pleases. Call the problem live if both sets are nonempty. A cherry
is an internal node with two leaves as children. Let $V(J)$ be
the minimum number of cherries in a separator. This is zero
precisely for problems that are not live. For a live problem,
with $J_{i,c}$ denoting the restriction $x_i=c$,
\[
 V(J)=\min_i\max\{1,V(J_{i,0})+V(J_{i,1})\}.
\]
We may assume all probes are fresh on their paths. Define $U_b(J)$
to be zero if $b$ is absent, one if only $b$ occurs, and otherwise
\begin{equation}\label{eq:direction}
 U_b(J)=\min\left\{2V(J),\ \min_i
                          (U_b(J_{i,0})+U_b(J_{i,1}))\right\}.
\end{equation}
These are the directional costs of~\cite{sub,width} applied to
partial problems.

\begin{lemma}\label{le:direction}
Restriction of the cube or deletion of constraints cannot increase
any of these costs. On a live problem
$V(J)\le U_b(J)\le2V(J)$. For a live pair of witnessed lists,
$U_b(J)=1$ if and only if the $b$ list has one row.
\end{lemma}
\begin{proof}
Pruning cannot create a cherry without losing one below it.
For $U_b$ view $2V$ as the price of stopping at a live node.
After restriction or deletion a stop on a newly nonlive node
costs at most one. The other stops also cannot cost more.
The bounds follow by induction in~\eqref{eq:direction}. In
particular when both children cease to be live the sum of
directional costs at a live parent is at least one.

On a live problem $U_b=1$ exactly when a single subcube can
contain all $b$ constraints while excluding all opposite ones.
For sufficiency test the pins and stop on any failure. For
necessity a unit-cost program cannot stop early at a live node,
and only one branch can contain any $b$ constraint. In the
witnessed case a cube containing a $b$ cone can only pin positions
in its row to $b$. Omitting even one position would include an
oppositely constrained point, by the witness there. This determines
the row uniquely.
\end{proof}

\begin{lemma}\label{le:product}
Suppose a partial list pair $J$ factors into a quotient and
disjoint slot pairs $J_i$ as in Lemma~\ref{le:rect}. Then for
every quotient row $P$ of sign $b$,
\[
                      \prod_{i\in P}U_b(J_i)\le U_b(J).
\]
\end{lemma}
\begin{proof}
Fix all bits outside the blocks of $P$ to $1-b$. A $b$ constraint
in every remaining block forces $b$. An opposite constraint in
\emph{one} block $i$ forces $1-b$, whatever the other blocks do.
Indeed the quotient has an opposite witness meeting $P$ only in
$i$, and all its outside positions have the required sign.

Keep just these product constraints. For this game prove the
inequality by induction on the total number of variables and
factors, allowing restricted partial factors. If a factor has no
$b$ constraint the product vanishes. A factor with only $b$
constraints can be fixed to one of them. Its cost is one. With
zero or one live factors left the assertion follows directly.

With at least two live factors, split in one of them. Each
resulting problem is live or has no $b$ constraints, so twice
its cherry count dominates its directional cost. By induction
the sum of the two directional costs is at least the product of
the untouched factors' costs times the sum of costs in the
split factor. This is at least the original product by
\eqref{eq:direction}. It suffices for every split option. Applying
the same argument to a minimizing split for the cherry count
shows $2V$ also suffices. Finally use Lemma~\ref{le:direction}
to restore the discarded constraints.
\end{proof}

\subsection{A cover by nested cores}
Even a tree with one cherry can have arbitrarily many leaves of
either sign. A bound using the logarithm of the number of such
leaves can be unaffordable when it has to be paid at many slots.
The following grouping removes this dependence.

\begin{definition}
For a family of rows of the same sign a \emph{chain} is a sequence
of distinct rows $P_j$ with sets $C_j\subseteq P_j$ called cores,
such that $|P_j\setminus C_j|\le1$ and
$C_j\subseteq C_{j+1}$. We impose increasing order of row size,
breaking ties by an arbitrary fixed order of the rows.
\end{definition}

\begin{lemma}\label{le:chains}
Any subfamily of one sign of a live witnessed pair $J$ has a
cover by at most $V(J)$ chains.
\end{lemma}
\begin{proof}
Take an optimal separating tree for $V$. At the extreme of a
$b$ row every position in the row must be read, since changing
that one bit gives an opposite constraint. Thus the row is
exactly the set of $b$ answers on its path. Assign the row to
any cherry below or at its final test, and take as core the
$b$ answers strictly before this test.

All final tests assigned to one cherry lie on the path to it.
Their preceding $b$ answers are nested. In a tree pruned of
unnecessary tests the final answer at a $b$ extreme must be $b$,
as otherwise the entire row has already been seen and one can
stop. Prune first, preserving optimality. Thus each core size
is one less than its row size, and equal-size cores in the same
group coincide. The prescribed tie order works.
\end{proof}

\begin{lemma}\label{le:cover}
For $H\ge1$ rows under the hypotheses of Lemma~\ref{le:chains},
put $R=\cl{\log(2H)}$. Without knowing $V(J)$ one can in
polynomial time find a multiset of at most $4V(J)R$ chains
covering every row at least $R$ times.
\end{lemma}
\begin{proof}
Give a row covered $a$ times weight $2^{-a}$. Repeatedly add
a maximum-weight chain until the condition holds. Use the
acyclic graph with vertices $(P,C)$ for all allowed cores of a
row and arcs to strictly later rows with a core containing $C$.
Maximum path weight is computed in row order.

With $t\le V(J)$ chains sufficient for a cover, each iteration
captures at least a $1/t$ share of the total weight and halves
that share. After $4tR$ iterations total weight is at most
$H2^{-2R}<2^{-R}$. There is also a cover by $H$ singletons, so
the number of iterations and the binary lengths of the weights
are polynomial in the input size.
\end{proof}

\subsection{Which positions can lie outside a core?}
For a quotient in Lemma~\ref{le:product}, fix a widest raw
$b$ row in each slot $J_i$. Lift each outer $b$ row $P$ to the
union of these chosen rows for $i\in P$. All lifts are distinct
actual rows of the same partial parent $J$. Apply
Lemma~\ref{le:cover} to the lifts, separately for the two signs.
Now project each core to the set of slots it meets. In each chain
we obtain outer rows $P_j$ and nested sets of slots $I_j\subseteq P_j$.
Every slot of $P_j$ is in $I_j$ except possibly one, which we call
private at that row. Privacy is relative to this occurrence in
the cover.

\begin{lemma}\label{le:private}
If $i$ is private at a $b$ row, then every $b$ row of $J_i$ is
a singleton.
\end{lemma}
\begin{proof}
The entire chosen raw row in block $i$ was lost in deleting at
most one position from the lift. It was chosen widest.
\end{proof}

This use of raw positions is essential to the payment rule.
Taking cores directly on the quotient would only say that a
slot had been dropped, with no bound on the cost of evaluating it.

\section{Compiling one gate}\label{sec:prices}

Fix a horizon $d\ge1$ for the total number of raw tests. A plan
for a live partial problem is allowed to give no answer at that
horizon. On earlier completion it must respect every constraint.
It must make at least one test. A fee is an upper bound on the
number of prediction mistakes on every path up to the horizon,
including interruptions. The plan and predictions depend only on
past answers. A bit by itself has fee one.

Consider a partial parent $J$ and a partition into slots for which
the factorization of Lemma~\ref{le:rect} holds. Suppose each slot
$J_i$ has a plan with a known positive integer fee $K_i$, satisfying
\begin{equation}\label{eq:fee}
                 K_i\le B\log(2V(J_i))
\end{equation}
for a common integer $B\ge1$. The costs $V,U_b$ need never be
computed.

\begin{proposition}\label{pr:compile}
There is a trial which returns a plan of fee at most
$64kB\log(2V(J))$ or reports failure. If a Boolean function
$g$ with $\kappa(g)\le k$ separates the quotient cones, the
trial succeeds. Given the child plans, the trial uses time
polynomial in $n,s,2^d$ and the bit lengths of the parameters
whenever $V(J),V(J_i)\le s$ and the two parent lists have at
most $s$ rows in total.
\end{proposition}
\begin{proof}
Use the covers from Section~\ref{sec:cost}. For sign $b$ let
$R_b$ be the required multiplicity. Initially give slot $i$ price
\[
  p_{i,b}=
  \begin{cases}
    0 &\text{if $J_i$ has only one row of sign $b$,}\\
    \cl{K_i/B} &\text{otherwise.}
  \end{cases}
\]
In either case $p_{i,b}\le3\log U_b(J_i)$, by
Lemma~\ref{le:direction} and~\eqref{eq:fee}. During the procedure
prices are integers that can only decrease.

\smallskip
\noindent\emph{Weights.}
Use the slot answers so far to retain the compatible rows in each
chain. An empty chain has weight zero. Otherwise give it weight
\[
           2^{\,e+\sum_{i\in I_*\ {\rm unasked}}p_{i,b}},
\]
where $I_*$ is the projected core of the \emph{original last}
row and $e$ is one if the first surviving row has an unasked
private slot, zero otherwise. These weights cannot increase.
Indeed, once $e=0$, all unasked slots of the first surviving row
are in its core and hence in all later rows. A reply killing this
row then kills the chain. If it survives, $e$ remains zero.

Write $W_b$ for total weight on sign $b$ and $W_b^0$ for its
initial value. Every compatible row is covered at least $R_b$
times, so $W_b\ge R_b$ while this sign survives. Writing $V=V(J)$,
Lemmas~\ref{le:product} and~\ref{le:cover} give
\begin{equation}\label{eq:initial}
          W_b^0/R_b\le 4V\cdot2(2V)^3,\qquad
          \log\frac{W_0^0 W_1^0}{R_0R_1}\le12\log(2V).
\end{equation}
In fact the sum of prices over the last core is bounded by three
times the logarithm of the product for the last row.

\smallskip
\noindent\emph{Selecting a slot.}
When one sign has no surviving row, finish with the other label,
choosing arbitrarily if neither survives. Otherwise put each
chain's weight on its first surviving row, projected onto unasked
slots. Each such row is nonempty by intersection with an opposite
surviving row. Find a sign $b$ and an unasked slot $i$ incident
to weight at least $W_b/k$. If there are none, report failure.
When the quotient has the asserted extension, apply
Lemma~\ref{le:heavy} to its restriction by the recorded slot
answers. Every projected row still forces its sign there, so
failure is impossible.

At least $W_b/(2k)$ weight comes from core occurrences of $i$
or at least this much from private occurrences. Choose one of
these classes. The following rules charge in units of $B$.
\begin{enumerate}
\item For private occurrences use Lemma~\ref{le:private}. Scan
the singleton positions in the child, predicting $1-b$. Stop
at the first $b$ and return $b$, or return $1-b$ after exhaustion.
The only possible mistake is a $b$ answer. Charge one unit then.
On this answer the selected first rows survive and lose their
private slot. Their weights at least halve.
\item For core occurrences with a unique $b$ row in the child,
test that row predicting $b$ and return $1-b$ on the first
failure, $b$ on exhaustion. Charge a unit only on failure, which
kills all the selected chains because every later row also
contains $i$.
\item In the remaining core case, decrease $p_{i,b}$ by one and
charge one unit. All selected chains contain $i$ in $I_*$ and
their weights halve. If the price is still positive, select again,
with no slot answer yet. If it reaches zero, immediately run the
child plan and record its answer.
\end{enumerate}

Both special scans separate the child constraints by intersection.
In the third rule all of the child's fee has been paid, including
the cost of a possible interruption. In fact the decrements of
this sign alone pay $B\cl{K_i/B}\ge K_i$. A position is removed
on its first recorded answer. Payments toward a different sign
can be left unused, as can earlier payments if a special scan
is ultimately used. A special scan interrupted without a reply
has incurred no mistakes.

Every charged step reduces $W_0W_1$ by a factor at most
$1-1/(4k)$. All other steps preserve or reduce it. Thus a valid
fee is
\[
       4kB\left(\cl{\log\frac{W_0^0W_1^0}{R_0R_1}}+1\right)
                 \le64kB\log(2V).
\]
Indeed each block of $4k$ charges at least halves the product,
and each charge starts with product at least $R_0R_1$.
This includes a last charge that makes the product zero.

\smallskip
\noindent\emph{Validity and simulation.}
A point constrained by a parent row keeps a compatible quotient
row throughout. Every requested slot in that row is constrained
by the corresponding child row and returns the required answer
if it finishes. Thus an early label respects the partial problem.
The process must request a slot since both signs are present at
the start, and can make only finitely many price decrements.

Simulate up to $d$ logical slot queries along every possible
sequence of replies, testing the frequency condition at every
selection including those making only a payment. The trial
rejects if any such selection fails. Every slot query requires
at least one raw test, so the simulation covers any computation
before the raw horizon. There are fewer than $2^{d+1}$ logical
nodes, with at most the total initial prices in payment steps
per path. Prices are $O(\log(2s))$ and all chain weights have
polynomial bit length. Child plans can be referenced in this
simulation. They will be expanded when the final tree is written.
\end{proof}

\section{Finding the layers and writing the tree}\label{sec:plan}

We now show how to find a grouping on which the trials succeed.
The canonical tree may contain blocks that have no counterpart
in the unknown formula. In the other direction a genuine gate
can use a union of several siblings instead of a single canonical
block. The grouping below handles both issues.

For a fixed trial value of $k$ and raw horizon $d$, set
$B_j=(64k)^{2j}$. Call a node available by round $j$ if we have
a valid plan for its inner pair with fee at most
$B_j\log(2V)$ for that pair. Initially the singleton leaves are
available with fee one. In round $j\ge1$ do the following at
each unavailable node $S$, using only plans available at the
end of round $j-1$.
\begin{enumerate}
\item Take the maximal available proper descendants of $S$.
These frontier blocks partition $S$.
\item At every complete node in the subtree of $S$ with at
least two immediate children on this frontier, merge all its
frontier children into one block. Perform the merges simultaneously
without iterating. They are disjoint. On each merged block use
Proposition~\ref{pr:compile} with its available children and
$B=B_{j-1}$. The quotient is a pure AND or OR, so $k=1$ suffices.
\item If a single block remains, use its plan. Otherwise try
Proposition~\ref{pr:compile} for $S$ with the resulting slots
and $B=64k B_{j-1}$. On success retain the plan for $S$.
\end{enumerate}
Every block used is rectangular. All fees obtained have the
required bound at scale $B_j$. Each partial problem used in a
plan is realized on a restriction of $g$ by Lemma~\ref{le:rect},
so its cherry count is at most $s$. The same holds for raw
subproblems in unsuccessful trials.

\begin{lemma}\label{le:round}
Under the hypothesis of Theorem~\ref{th:composed}, assume
Lemma~\ref{le:enough} has finished without finding a new prime.
Then the root is available by round $h$.
\end{lemma}
\begin{proof}
Use the hidden formula restricted to $I$ with the prescribed
outside pins, simplifying constants and irrelevant positions.
Every genuine input block of each gate is a module of $g$.
This follows by fixing the exterior and using the fact that a
nonconstant increasing unary map is the identity. All these
blocks are therefore rectangular.

For an internal canonical node $S$, let $A$ be the smallest
genuine formula node containing $S$. Its input blocks $M_i$ are
rectangular and $S$ is strong. Consequently $S$ is a union of
at least two of the $M_i$. We show by induction that $S$ is
available by the height $j$ of $A$. Consider an $M_i$ inside
$S$. If it is canonical, the induction hypothesis puts it on or
below the frontier in round $j$. Otherwise it is a union of at
least two children of its smallest canonical container $C\subseteq S$.
Indeed each child is strong, and $M_i$ is contained in no one
child. The node $C$ is complete by partitive decomposition.
All children making up $M_i$ are available by round $j-1$,
since they lie inside a proper genuine child of $A$.
If the frontier already groups $C$ in one block there is nothing
to show. Otherwise these children of $C$ are themselves on the
frontier, so the simultaneous merge puts all of $M_i$ in a
single slot. In both cases the final trial partition of $S$
coarsens the partition by genuine inputs of $A$ lying in $S$.

To see why this is sufficient, take the partial pair on $A$ and
contract all its genuine children. Its lists are genuine primes
of the gate at $A$ by the disjoint substitution rule. First
expose the part on $S$ in that quotient. Then contract any
coarser trial blocks. These are operations on rectangular sets
of the signed lists, as in Lemma~\ref{le:rect}. Each can be
performed by simultaneously restricting the two bounding
functions, so their result contains a restriction of the genuine
gate between its bounds. The final trial cannot fail, regardless
of the earlier choices of plans or their prices. This proves the
induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:composed}]
Determine constants by the two corners, also when $n=0$.
Otherwise in the current pass close the lists under witnesses,
run Lemma~\ref{le:enough} and form the canonical tree.
Try $d=1,\ldots,n$ in order and, at each $d$, try integer
denominators from one to $|I|$. Larger values give no extra
guarantee as every nonempty list of nonempty supports has a
coordinate with relative weight at least $1/|I|$. For each
trial use the preceding rounds until the root is available or
a round adds nothing. This takes at most $n$ rounds. Under the
promised bound, if progress stopped prematurely, take an
unavailable node of smallest genuine containing height. The
argument of Lemma~\ref{le:round} uses only availability of the
strictly lower genuine heights and the current scale, so it would
succeed in that very round.

Expand an available root plan to $d$ raw tests, or earlier
completion. On any path each actual input bit is fresh by the
disjointness of slot blocks and the use of at most one program
per slot. At any earlier leaf check its predicted label at the
most adverse completion of the raw path, including all coordinates
outside $I$. If it fails, shrink that point globally for its
actual sign. This finds a new prime since the leaf respects
every known cone. Restart. At depth $d$ check both extremal
completions, label determined leaves correctly, and count the
remaining leaves as unresolved. We may give those leaves any
label. Return a tree when the unresolved mass is at most $\eps$.

In a pass without a restart at the promised parameters the root
fee is at most $B_h\log(2s)$. Thus by Lemma~\ref{le:mistakes}
the computed mass suffices by depth $D$, and depth $n$ always
suffices. The case $k>|I|$ also follows by using $|I|$ in the
argument, since all remaining gates have arity at most $|I|$.
No pass can go beyond $D$ before returning a tree or enlarging
the known lists. There are at most $s$ additions in total.

The number of trials per pass is polynomial in $n$. The scales
used have $O(n\log(2n))$ bits and the costs of subprograms obey
the estimates of Proposition~\ref{pr:compile}. At most $2^d$
actual leaves and $2^d-1$ internal nodes are written in each
expansion, including any stopped at a disagreement. Each
occurrence of a call on a different history is expanded afresh.
Between raw tests there are only polynomially many operations
along the nested programs. This proves the stated total bound.
\end{proof}

\subsection{A family with no proper modules}\label{sec:example}
Here is a concrete distinction between bounded sign degree and
some other gate hypotheses. The example also has limiting bias
one half. Take two odd primes $p,q$, with $p$ tending to infinity
and $q>p^3$. Use $p$ bits $x$ and $q$ bits $y$ on separate cycles.
For any cycle input $z$ write $a(z)$ for its number of adjacent
pairs of ones. Put $m=(p-1)/2$, $t=\fl{p/4}$ and set
\[
 f(x,y)=\ind\!\left\{
 (3q+3p)(|x|-m)+a(x)+|y|+\frac{a(y)}{q+1}>t
 \right\}.
\]
The function is increasing of threshold degree at most two
(shift the threshold slightly if needed). It is zero below layer
$m$ of $x$ and one above it, proving the bias claim. At layer
$m$ one can read $y$ up to the $(t+1)$st one or exhaustion.
Consequently it has an exact tree with at most
$s=2^p\sum_{j=0}^{t+1}\binom qj$ leaves, so $\log s=o(q)$.
The binomial count follows by encoding a stopped path by its
observed ones, completing with zeros. Every positive certificate
needs at least $m$ ones in $x$ and every negative one at least
$p-m$ zeros there.

Both cyclic shifts preserve the function. Neither set of bits is
fully interchangeable. For $x$ compare patterns on layer $m$
with zero and $m-1$ adjacent pairs, taking $y=0$. For $y$ use
$|x|=m$ with $a(x)=0$ and compare patterns on layer $t$ with and
without adjacent ones. These facts imply relevance on both cycles.
In particular there is no dominant variable, where dominance
means that moving a one from any other position to that position
cannot decrease the answer. By rotations a dominant variable would
make all positions on its cycle dominant and hence interchangeable.

There is no proper module of size at least two. Indeed two strong
modules related by a rotation are equal or disjoint. A strong
module meeting both cycles must therefore be invariant under
each rotation, hence full. A strong module contained in a single
cycle has translates partitioning it, so by primality it is a
singleton or the whole cycle. Neither whole cycle is a module.
Fixing $y$ to zero or one throughout gives different active
$x$-sections. Fixing $x$ on layer $m$ with $a(x)=0$ or $1$
gives different active $y$-sections for large $p$. Such $x$
exist by spacing all ones apart or joining just one pair.
By the partitive description above, the only remaining way there
could be a proper nonsingleton module would give a complete root,
contrary to the lack of symmetry. For the $y$ positions, equivalence
under transpositions preserving $f$ gives classes permuted
transitively by the rotations. Their size divides $q$, so each
is a singleton.

This example needs an unbounded number of interchangeable input
classes relative to $\log s$ and has unbounded minimum certificate
size for both signs. It illustrates the difference in hypotheses.
It is not a lower bound against other learning algorithms.

In particular the example also separates our hypothesis from
the arity condition in the learner for arbitrarily nested graph
gates~\cite[Theorem~1.2]{nested}. That theorem permits small
arbitrary gates, graph gates and their duals, disjoint substitution
and dominant tests. Here the root can only be an arbitrary gate
on all the variables. The single-cycle example of
\cite[Section~8.2]{nested} gives a related distinction. For $N$
positions and $3\le k\le N/3$ it accepts sets containing a
$k$-subset other than a cyclic interval. It too has threshold
degree at most two. Indeed, test whether
\[
             (2N+1)(|z|-k)+(k-1)-a(z)>0.
\]
At weight $k$ exactly the intervals have $k-1$ adjacent pairs.
Every larger set contains an allowed $k$-subset, as shown
in~\cite{nested}. Theorem~\ref{th:simple} works without a cyclic
order, a value of $k$, or a promise that the target belongs
to either of these examples.

\section{A limitation of complete-list frequencies}\label{sec:bad}

The first learner used whatever primes had been discovered so
far. One might hope that access to \emph{all} primes, together
with influence information, would suffice for a general polynomial
bound by the same split principle. We give an obstruction to this
hope. The type of allowed information differs from the rule in
\cite{greedy}, which includes coordinates of short primes. The
use of monotone switches to make local tests costly is related to
\cite{wang,greedy}. Here the selectors have low frequencies in
both lists. The data blocks have very many primes of both signs.

For a restriction, define the relative frequency of a free
coordinate on sign $b$ as the fraction of rows of that sign
containing it. We allow either the full list of primes of the
restriction or the list obtained from \emph{all} original $b$
primes by retaining compatible ones and deleting pinned bits,
with multiplicities. The second may have redundancies. Let
$\Inf_i$ be the probability that flipping $i$ changes the value,
on the uniform free cube.

\begin{theorem}\label{th:greedy}
For $r$ tending to infinity, there is a family of increasing
targets with parameters
\[
\begin{gathered}
 w=r\cl{\log r},\quad d=\cl{\log(w^2r^2)},\quad a=w^2d,\quad L=100ra+1,\\
 n=r(a+L),\qquad s=2^{ra+L}.
\end{gathered}
\]
Each target has an exact tree with at most $s$ leaves. Fix
$0<c\le1$ and $0<\eps<1/2$. Consider any tree with fresh tests
which, apart from at most $E=\fl{w/8}$ arbitrary tests per path,
uses one of the following rules at each node.
\begin{enumerate}
\item Choose either sign and either complete-list convention.
Let $u$ be the $\fl{L/2}$th largest relative frequency there.
Use any coordinate of frequency at least $cu-c/(20r)$.
\item Let $v$ be the $\fl{rL/2}$th largest influence.
Use any coordinate of influence at least
$cv-\delta_r$, where $\delta_r=o(1/(r\sqrt L))$.
\end{enumerate}
Use zero for absent ranks or an empty list. Stopping and leaf
labels are unrestricted. If the error is at most $\eps$, the
tree has $\Omega_\eps(2^{\fl{rL/64}})$ leaves. In particular
no polynomial in $n,s$ suffices for these rules.
\end{theorem}

\subsection{Construction}
Let $Y_1,\ldots,Y_r$ be majorities of $L$ bits each and
$G_1,\ldots,G_r$ be switches of $a$ bits each. All input sets
are disjoint. Set
\[
 f=\begin{cases}
     0&\text{no switch is one},\\
     Y_i&\text{only switch $i$ is one},\\
     1&\text{at least two switches are one}.
    \end{cases}
\]
This operation is increasing in every argument. Reading all
switches first leaves at most one majority, proving the size
bound.

Each $G_i$ is an OR of $w$ disjoint conjunctions of $w$ copies
each of the same increasing $d$-bit threshold $H$. We choose
the success probability of $H$ as follows. Let $\lambda>0$ solve
$(1+\lambda/2)\exp(-\lambda)=1/2$. Choose $\phi$ to be the
nearest multiple of $2^{-d}$ to the solution $q\in(0,1)$ of
\[
                    1-(1-q^w)^w=\lambda/r .
\]
Let $H$ accept the largest $2^d\phi$ binary words in integer
order. By coupling the $w^2$ copies to coins of bias $q$,
\begin{equation}\label{eq:switch}
 \begin{split}
 p=\Pr[G_i=1]&=\lambda/r+O(1/r^2),\\
 \phi^w=1-(1-p)^{1/w}&=\Theta(1/(rw)),\qquad
 1-\phi=O(\log(rw)/w).
 \end{split}
\end{equation}
In particular $H$ is nonconstant for all sufficiently large $r$.

Call a copy of $H$ touched as soon as any of its raw bits is
tested. Consider any prefix at which at most $E$ copies in
total have been touched. All switches are still nonconstant.
Every conjunction has untouched copies and every switch has
untouched conjunctions.

\begin{lemma}\label{le:disperse}
At such a prefix every free switch bit has relative frequency
at most $1/(w-E)$ in either list of $f$ and under either
convention. A bit of an untouched copy has influence at most
$2(1-\phi)\phi^{w-1-E}$.
\end{lemma}
\begin{proof}
A positive prime of a switch uses one conjunction, with
independent choices of positive primes inside it. At least $w-E$
conjunctions are completely untouched. An affected conjunction
has at most its original number of choices, since restriction
only discards rows or projects them. A negative prime chooses
one negative row from one copy of $H$ per surviving conjunction.
Within that conjunction at least $w-E$ untouched copies contribute
full counts. A conjunction already forced to zero is omitted.
With multiplicities the original product still factors over the
groups and only incompatible choices are deleted. These arguments
give the stated bound within a switch. Every occurrence of that
switch in the outer list uses all its options equally often,
by disjoint substitution. Under the reduced convention simplify
fixed majorities first.

To change $f$, a flip in an untouched copy must change $H$ and
all the other untouched copies in its conjunction must be one.
These events are independent. The former has probability at most
$2(1-\phi)$ by counting the endpoints with value zero.
\end{proof}

\subsection{Fair paths and high ranks}
For the uniform input generate a separate stream of independent
fair answers for the probes in each majority, in the order made,
and independent switch bits. This gives the correct path law
even for adaptive choices. Write $t_b$ for the number of occurrences
of $b$ among the first $t$ answers of a stream. With probability
$1-o(1)$ both of the following hold.
\begin{enumerate}
\item For every stream, $t\le L$ and $b$, one has
$|t_b-t/2|\le L/100$.
\item For at least three quarters of the streams, for every
$t\le L$ one has $|t_1-t_0|\le4\sqrt L$.
\end{enumerate}
The first follows from Hoeffding's bound~\cite{hoeffding} and a
union bound over the prefixes. For the second, a signed random
walk stopped at the first crossing or time $L$ has expected square
equal to its expected stopping time, at most $L$, by summing
the conditional increments of the square. Thus each stream fails
with probability at most $1/16$. Use independence across streams
and Chebyshev's inequality. We call these trajectories good.
Goodness will be used to bound the observed counts. All frequencies
and influences are for the actual cofactor, without conditioning
its free bits on goodness.

\begin{lemma}\label{le:high}
Along a good trajectory before $D_*=\fl{rL/64}$ probes, if at
most $E$ copies have been touched, neither rule can make a first
probe into a new copy of $H$.
\end{lemma}
\begin{proof}
For either sign there is a majority with $t\le L/64$ probes.
Its minimal rows of that sign choose $(L+1)/2-t_b$ among $L-t$
positions. Their count is at least $2^{0.94L}$ for large $L$.
For instance put $j=\fl{0.48L}$. One can choose $j$ of $2j$
positions and pad with a fixed subset of the other free positions,
since at least $j$ positions must be taken and at least $j$ omitted.
Now $\binom{2j}j\ge 2^{2j}/(2j+1)$. The count with multiplicity
is at least as large.

Each such row contributes to a distinct occurrence in the
corresponding list for $f$. For the positive sign take a positive
switch row in the same block. For the negative sign take negative
switch rows in all other blocks. These combinations are minimal
under reduction since the chosen majority is nonconstant and
any of the other switches can also be made active. The same products of compatible rows exist under the
original convention.

Every row involves data from at most one majority. For ones
one either forces two switches on, or one switch and its data.
For zeros one either forces all switches off, or all but one
and the remaining data to zero. Some of these possibilities
can disappear when data are fixed. For the convention with
multiplicity use the original data block of a row even if that
part projects to the empty set.

In a block with $t\ge L/4$ there are at most $2^{3L/4}$ reduced
data rows, and at most $2^{L-t_{1-b}}\le2^{0.885L}$ compatible
original data rows. Consequently the total contribution of such
blocks and the pure switch rows is at most
\[
                 (r+1)2^{ra}\,2^{0.885L}=o(2^{0.94L}).
\]
Here $2^{ra}$ counts all choices of the switch support, using
the original support in the multiplicity case. Thus some block
with $t<L/4$ contributes at least $1/(2r)$ of the list. Each
of its more than $3L/4$ free positions has within-block relative
frequency at least $1/4$, by the threshold count. With multiplicity
the fraction is $((L+1)/2)/(L-t_{1-b})$. The outer choices are
independent of which such data row is used. We obtain
$u\ge1/(8r)$, excluding all switch bits under the first rule
by Lemma~\ref{le:disperse} and $w/r\to\infty$.

For the influence rule, first note that at any fixed switch
transcript with at most $E$ touched copies we can replace all
touched copies by fresh ones. The conditional chance of changing
any switch under this coupling is at most
\begin{equation}\label{eq:couple}
                       2E\phi^{w-E}=o(1).
\end{equation}
Indeed at most $E$ conjunctions are affected, each needing at
least $w-E$ untouched copies to be one. This estimate is uniform
in the transcript, including when given all the raw data bits.
At a fixed feasible transcript the remaining raw bits are still
independent and fair. Each switch is active with probability at
least $1-(1-\phi^w)^{w-E}=\Omega(1/r)$. The probability that
all other switches are off is bounded below by a positive
constant, by~\eqref{eq:couple} and $(1-p)^{r-1}\to e^{-\lambda}$.
These two events are independent in the restriction.

At least $5/8$ of the blocks have $t\le L/8$ and signed partial
sums bounded by $4\sqrt L$. For each remaining bit there the
chance that the other bits of its majority tie, including past
observations, is $\Omega(1/\sqrt L)$. Indeed we need a binomial
count with $L-t-1$ trials at distance at most $2\sqrt L$ from
the center. Stirling's formula gives the bound uniformly in this
range, and the parity is correct since $L$ is odd. Each such bit
therefore has influence $\Omega(1/(r\sqrt L))$. There are at least
$(5/8)(7/8)rL>rL/2$ of them. By~\eqref{eq:switch} and
Lemma~\ref{le:disperse} a bit in an untouched copy has influence
at most
\[
      O\left(\frac{\log(rw)}{w(rw)^{7/8}}\right)
                         =o\left(\frac1{r\sqrt L}\right),
\]
using $L=O(r^3\log^3r)$. This excludes a new copy under the
second rule as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:greedy}]
Given all raw data bits but no switch information, the conditional
probability of a one is
\[
          M=\Pr[\text{at least two active}]
                        +p(1-p)^{r-1}\sum_iY_i .
\]
Its mean tends to $1-(1+\lambda/2)e^{-\lambda}=1/2$ and its
variance is $O(1/r)$ by independence of the majorities.
Hence $\ee|M-1/2|=o(1)$. Even if given the transcript of a
strategy touching at most $E$ copies, the conditional probability
changes by $o(1)$ uniformly by~\eqref{eq:couple}. The minimum
prediction error, averaged over data and transcript, is therefore
at least $1/2-o(1)$.

Truncate the given tree just before it would enter an $(E+1)$st
copy and output an arbitrary label there. On good trajectories
the original cannot reach such a probe before depth $D_*$, by
Lemma~\ref{le:high} and the exception budget. The change in
error is at most the probability of a bad trajectory plus the
probability the original reaches depth $D_*$. Thus for error
at most $\eps$ a mass of at least $1/2-\eps-o(1)$ reaches that
depth. Each such node has mass $2^{-D_*}$ and requires at least
one leaf occurrence. Finally $\log s=\Theta(r^3\log^3r)$ and
$D_*=(\log s)^{4/3-o(1)}$. This argument holds for each returned
tree, regardless of the training procedure.
\end{proof}

\section{Checks and remaining question}

The algorithms take only membership access in the stated model.
A reference implementation represents rows by bit masks. It
retains multiplicity in the cover, checks both the one-step
weight inequalities and the lower bound from redundancy, and
expands plans by a stack of pending slot queries. Some
reproducible checks are as follows.

\begin{itemize}
\item On all $7{,}581$ increasing truth tables on five bits we
used the exact minimum leaf count as the promise. With and
without inclusion reduction, at zero error as an additional test
and at $\eps=1/4$, the first learner passed all $30{,}324$ trials.
In particular we checked the unresolved mass separately from the
actual error. The zero-error option increases the depth until
all leaves are determined and has no asserted polynomial bound.
\item In a signed quadratic example on $12$ bits, take
$0\le i<j<12$ with $(3i+7j+ij)\bmod 11<5$ as the edges $E$.
With
\[
        f(x)=\ind\{12|x|-\sum_{ij\in E}x_ix_j\ge
                                  72-\fl{|E|/4}\},
\]
the first learner with inclusion reduction and $\eps=1/4$
returned $976$ leaves and made $242$ errors on $4{,}096$ words.
The rule used the lowest numbered bit on a frequency tie
within a sign and preferred sign zero across signs.
\item The composition learner was checked on all $199$ increasing
functions through four bits at both tolerances. Separate
enumeration on one through four bits considered all full-support
pairs of sublists of true primes closed under witnesses.
There were $198$ pairs with a specified increasing extension,
including $72$ with a missing row. Direct comparison of active
sections, dynamic programming for $V,U_0,U_1$ and inspection of
$527$ partitions of distinct pairs checked the block and price
claims. In another test, an OR of three disjoint majorities of
three bits was learned exactly with $66$ leaves. The observed
two rounds were found using trial denominator one. A successful
test does not require the promised bound to hold on every
possible restriction.
\item A small version of Section~\ref{sec:bad} has two switches,
each an OR of two disjoint ANDs of two raw bits, and two
three-bit majorities. It has $16$ positive and $40$ negative
primes. For $151$ prefixes, we checked projections against
direct minimization on the free cube. These finite tests do
not imply the asymptotic separation.
\end{itemize}

The obstruction in Theorem~\ref{th:greedy} assumes complete
lists. The partial learner can react to missing terms, but the
theorems here do not bound the cost of all its splits by a
constant times $\log s$ without a structural hypothesis.
The factor from the individual gates in Theorem~\ref{th:composed}
also accumulates with height. A general polynomial-time proper
learner for increasing targets is still sought.

\end{document}